\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Subexponential classical estimation of Gauss sum phases in fixed characteristic},
  pdfauthor={S. Whitlock},
  pdfkeywords={Gauss sums, phase estimation, finite fields, fixed characteristic, classical algorithms, Hayes characters, irreducible polynomials, Fourier sampling}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ii}{\mathrm i}
\newcommand{\U}{\mathcal U}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Rea}{Re}
\newcommand{\ee}[1]{\mathrm e(#1)}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\detokenize{#1}}}
\title{Subexponential classical estimation of\\Gauss sum phases in fixed characteristic}
\author{S.~Whitlock\\{\small CESQ-ISIS (UMR7006), University of Strasbourg and CNRS}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $q=p^n$ with $p$ a fixed prime and $R=\sqrt{n\log_p n}$.
We estimate Gauss sum phases classically over $\mathbb F_q$ by
evaluating a Fourier expansion derived from products of random
polynomials. For each prescribed nontrivial multiplicative character,
sampling Fourier terms gives angular error at most $2^{-r}$ with
probability at least $3/4$ in $2^{2r}p^{(3\sqrt3/2+o(1))R}$ expected
bit operations for $1\le r=o(n)$. For $1\le r=o(R)$ the full transform
costs $p^{(1/\sqrt2+o(1))R}$ expected bit operations. Both methods
achieve root mean square error at most $2^{-r}$, averaged over the
random draws for sampling and over nontrivial multiplicative
characters for the full transform. Both guarantees hold simultaneously
for all nontrivial additive characters.
\end{abstract}

\section{Gauss sum estimation}

Let $q=p^n$ with $p$ a fixed prime and $n\ge2$.
Then $\log q=n\log p=\Theta(n)$.
For a nontrivial multiplicative character of $\F_q^\times$ and a
nontrivial additive character of $(\F_q,+)$, the Gauss sum has
modulus $\sqrt q$. Dividing by $\sqrt q$ leaves a complex number
of modulus one, determined by its phase.

Direct summation involves computing $q-1$ terms, which is exponential
in $n$. Van Dam and Seroussi~\cite[Theorem~1]{vds} give a
polynomial-time quantum algorithm that estimates the phase to
inverse-polynomial accuracy in $n$
(see also Kammerlander et al.~\cite[Section~2.6]{compendium}).
Babbush et al.~\cite[Table~II]{babbush} also identify Gauss sum estimation
as a candidate for average-case quantum advantage.

We present a subexponential classical algorithm for estimating Gauss sum
phases in fixed characteristic. For every prescribed pair of nontrivial
characters, it achieves inverse-polynomial accuracy in $n$ with
probability at least $3/4$.

Put $N=q-1$ and $\ee{v}=\exp(2\pi\ii v)$.
The input specifies $\F_q=\F_p[X]/(f)$ by a monic irreducible
$f\in\F_p[X]$ of degree $n$ and supplies a generator $\gamma$
of $\F_q^\times$.
Write $\xi=X\bmod f$ and $\Tr=\Tr_{\F_q/\F_p}$. For $j\in\Z/N\Z$ put
\[
 \chi_j(\gamma^t)=\ee{jt/N},\qquad \psi(x)=\ee{\Tr(x)/p},\qquad
 G_j=\frac1{\sqrt q}\sum_{x\ne0}\chi_j(x)\psi(x).
\]
A character is trivial if it is identically $1$ on its group.
Thus $\chi_j$ is trivial exactly when $j=0$ in $\Z/N\Z$.
The characters $x\mapsto\psi(yx)$ for $y\in\F_q^\times$ are
precisely the nontrivial additive characters, by nondegeneracy of
the trace pairing. We have $G_0=-1/\sqrt q$ and $|G_j|=1$ for $j\ne0$.
Indeed, grouping pairs in $q|G_j|^2$ by their ratio $u$ gives an
inner additive sum of
$N$ at $u=1$ and $-1$ elsewhere. For $j,y\ne0$ define $\theta_{j,y}$ by
\[
 e^{\ii\theta_{j,y}}=\frac1{\sqrt q}\sum_{x\ne0}\chi_j(x)\psi(yx)
   =\overline{\chi_j(y)}G_j .
\]
We measure angular error in radians modulo $2\pi$ by
$d(\alpha,\theta)=\min_{m\in\Z}|\alpha-\theta+2\pi m|$.

For $j\ne0$ we compute a complex dyadic approximation $T_j$ to $G_j$
independently of $y$. For each $y\ne0$ we rotate $T_j$ and use a
fixed rounding rule to obtain $\widehat\theta_{j,y}$. Write
\[
 \Delta_j=\max\big\{|T_j-G_j|,\ \max_{y\ne0}
 d(\widehat\theta_{j,y},\theta_{j,y})\big\}.
\]
Classical costs count expected bit operations for one input, including
preprocessing and character evaluation. The asymptotics are uniform in
$f,\gamma,j,y$ for fixed $p$ and each admissible precision sequence.
Constants in $O_p$ and $\poly$ may depend on $p$.

Put $R=\sqrt{n\log_p n}$ and let $r=r(n)\ge1$ be an integer with
$r=o(n)$.

\begin{theorem}\label{thm:main}
For every field presentation and generator, both algorithms satisfy
\[
  \big(\E\Delta_j^2\big)^{1/2}\le 2^{-r-1}.
\]
\begin{enumerate}
\item\label{item:worst}
For each prescribed $j\ne0$, the expectation is over the random
draws of the sampled transform. Its expected bit cost is
$2^{2r}p^{(3\sqrt3/2+o(1))R}$. Apart from character evaluation it
uses polynomial working space.
\item\label{item:ordinary}
For the full transform the expectation is over uniform $j\ne0$ alone.
The transform runs over frequencies at a single input $j$.
Randomness affects only the running time. Its expected bit cost is
$p^{D_r+o(R)}$, where
\[
 D_r=r\log_p2+\sqrt{(r\log_p2)^2+R^2/2}.
\]
\end{enumerate}
\end{theorem}

For every prescribed $j\ne0$, Markov's inequality gives
$\Pr(\Delta_j>2^{-r})\le1/4$ for the sampled transform.
For $r=o(R)$ we have $D_r=(1/\sqrt2+o(1))R$.
Taking $r=2s-1$ in the second part gives, by the same inequality,
\begin{equation}\label{eq:mse}
 \Pr_j(\Delta_j>2^{-s})\le 2^{-2s}.
\end{equation}
The exceptional set is common to all $y\ne0$. For instance,
$s=\lceil\sqrt n\rceil$ preserves both leading constants.
For angular error $n^{-A}$ with $A>0$ fixed, the costs are as follows.
\begin{center}
\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llcc@{}}
\hline
Method & Expected bit cost & Fraction covered & Success\\
\hline
Direct summation & $q\,\poly(n)$ & $1$ & $1$\\
Fourier ratio (Appendix~\ref{sec:point}) & $q^{1/2+o(1)}$ & $1$ & $1$\\
Sampled transform & $p^{(3\sqrt3/2+o(1))R}$ & $1$ & $\ge 3/4$\\
Full transform & $p^{(1/\sqrt2+o(1))R}$ & $\ge 1-n^{-2A}$ & $1$\\
\hline
\end{tabular}
\end{center}
For a prescribed character, it remains open whether a classical algorithm
can achieve this accuracy in time polynomial in $n$.

\paragraph{Why the evaluation changes.}
We replace a uniform nonzero field element by a scaled product of two
random monic polynomials of degrees $n$ and $\ell$ evaluated at $\xi$.
Write $T_j^*$ for the resulting weighted sum. We will prove
\[
 \E_{j\ne0}|T_j^*-G_j|^2\le p^{-\ell}V_0,\qquad
 \max_{j\ne0}|T_j^*-G_j|^2\le p^{n-\ell}V_0 .
\]
We obtain $V_0$ by applying Parseval to the first polynomial and
a uniform prime sum bound to each factor of the second.
At fixed $V_0$, the second bound asks for
a Fourier expansion of length $p^\ell$ larger by a factor $q$ at
the same accuracy, up to rounding $\ell$ to an even integer. We sum
the short expansion in full and sample terms of the long one.

Appendix~\ref{sec:point} gives a separate Fourier ratio method
at arbitrary precision.

\section{Two applications of Parseval's identity}\label{sec:tools}

Throughout, polynomials in sums and products
are monic over $\F_p$, and primes are monic irreducibles. Write
$\Lambda(P^a)=\deg P$ for a prime $P$ and $a\ge1$, with $\Lambda=0$
elsewhere. If $I_e$ counts primes of degree $e$, factorization of
$X^{p^m}-X$ gives $\sum_{\deg g=m}\Lambda(g)=\sum_{e\mid m}eI_e=p^m$.
For $k\ge0$ retain the first $k$ coefficients of $h$ after its leading
one by setting
\[
 h^*=z^{\deg h}h(1/z)\pmod{z^{k+1}}\in U_k=1+z\F_p[z]/(z^{k+1}).
\]
Reversal preserves products~\cite[Section~4.1]{kr}, so $(gh)^*=g^*h^*$.
Put $b=1/f'(\xi)$, which exists by separability,
and $e_p(x)=\ee{x/p}$ for $x\in\F_p$.

\subsection{The character sums}

A block $F$ is a product of independent uniform primes, one of each
degree in a set $D_F\subset\{1,\ldots,n-1\}$. Define
\[
 H_F=\prod_{e\in D_F}I_e,\qquad C_F=\frac{p^{\deg F}}{H_F},\qquad
 Z_F(i,\lambda)=\sqrt{H_F}\,\E_F[\chi_i(F(\xi))\lambda(F^*)]
\]
for $i\bmod N$ and $\lambda\in\widehat U_k$. These quantities multiply
over the factors of $F$. The degree identifies each prime, so $F$ is
uniform on exactly $H_F$ polynomials.

If $\phi$ maps the support of $F$ injectively into a finite abelian
group $G$, Parseval gives
\begin{equation}\label{eq:collision}
 \E_{\rho\in\widehat G}\left|\sqrt{H_F}\,\E_F[w(F)\rho(\phi(F))]\right|^2
 =1\qquad (|w(F)|=1).
\end{equation}
Indeed, orthogonality leaves only equal polynomials in the square.

For $i\ne0$ we also have the uniform bound
\begin{equation}\label{eq:block}
 C_F |Z_F(i,\lambda)|^2\le (n+k+3)^{2|D_F|}.
\end{equation}
For a nontrivial character $\eta$ of $\F_q^\times$, extended by
$\eta(0)=0$, and any character $\lambda$ of $U_k$, we use
\begin{equation}\label{eq:weil}
 \left|\sum_{\deg g=m}\Lambda(g)\eta(g(\xi))\lambda(g^*)\right|
 \le(n+k-1)p^{m/2}\qquad(m\ge1).
\end{equation}
Gorodetsky~\cite[Eq.~(3.8)]{gor} derives this bound for Hayes
characters~\cite{hayes} from the explicit formula and the Riemann
hypothesis for their $L$-functions. He credits Rhin~\cite{rhin} with
deducing the latter from Weil's theorem. The product character is
nonprincipal because at degree $n+k$ one can prescribe
the leading coefficients and then choose the remaining $n$ coefficients
to give any residue modulo $f$. In particular \eqref{eq:weil} applies
even when $k>m$.

We adapt Gorodetsky's prime sum estimate~\cite[Lemma~3.1]{gor}
to a mean over primes (see also Hsu~\cite[Theorem~2.1]{hsu} for $k=0$).
Fix $1\le e<n$ and put $t=p^{e/2}$. The proper prime powers have total weight
\[
 R_e=p^e-eI_e\le\sum_{d\le e/2}p^d\le2(t-1)\le t^2/2,
\]
so $eI_e\ge p^e/2$. Let $M_e$ be the mean of
$\chi_i(P(\xi))\lambda(P^*)$ over primes of degree $e$.
In \eqref{eq:weil} with $m=e$ and $\eta=\chi_i$, replace the character
value at each proper power by $M_e$. The sum becomes $p^e M_e$ and
changes by at most $(1+|M_e|)R_e$. Dividing by $t$ gives
\begin{equation}\label{eq:prime}
 t|M_e|\le n+k-1+(1+|M_e|)R_e/t\le n+k+3 .
\end{equation}
Multiply over the degrees and square to obtain \eqref{eq:block}.

\newpage
\subsection{The column and the rows}\label{sec:field}

Take independent blocks $A,B$ of degrees $n,\ell$, where $\ell$ is
positive and even and $k=\ell+1\le2n$. The blocks may share degrees.
Call such pairs admissible. Put $h=|D_B|$ and
\[
 C=C_A C_B,\qquad V_u=C_A(n+u+3)^{2h}\quad(u=0,k).
\]
Index the rows by field characters and the columns by characters of $U_k$,
\begin{equation}\label{eq:array}
 K_{i,\lambda}=\frac Nq\sqrt C\,Z_A(i,\lambda)Z_B(i,\lambda).
\end{equation}
We use the column $\lambda=1$ to bound the error. To evaluate
at $j$ we use only the entries of row $j$ indexed by
$\mathcal L$, the characters of $U_k$ satisfying
$\lambda(1+uz^k)=e_p(u)$ for $u\in\F_p$. This is a coset of the
characters of $U_\ell$ pulled back to $U_k$, of size $p^\ell$.

\begin{lemma}\label{lem:both}
The column bound holds for every admissible pair, the row bound for $\ell\ge n$.
\[
 \underbrace{\E_{i\ne0}|K_{i,1}|^2\le V_0}_{\text{column}},\qquad
 \underbrace{\E_{\lambda\in\mathcal L}|K_{j,\lambda}|^2\le V_k}_{\text{row}}
 \quad(j\ne0).
\]
On these rows $\E_{\lambda\in\mathcal L}|Z_F(j,\lambda)|^2=1$
for both $F=A,B$.
\end{lemma}
\begin{proof}
For $i\ne0$, \eqref{eq:block} on $B$ gives
$|K_{i,\lambda}|^2\le V_u|Z_A(i,\lambda)|^2$ with $u=k$ on the row
and $u=0$ on the column since $\lambda=1$ factors through $U_0$.

\emph{Column.} The map $A\mapsto A(\xi)$ is injective. Two monic
degree-$n$ polynomials differ by a polynomial of degree less than $n$,
and $f$ divides no block. By \eqref{eq:collision} the mean of
$|Z_A(i,1)|^2$ over all $i$ is one. Since $|Z_A(0,1)|^2=H_A$, we have
$\sum_{i\ne0}|Z_A(i,1)|^2=N-H_A\le N-1$.

\emph{Row.} Fix $\lambda_0\in\mathcal L$ and write
$\lambda=\lambda_0\rho$ with $\rho$ uniform on $\widehat U_\ell$.
For $F=A,B$, the map $F\mapsto F^*\bmod z^{\ell+1}$ retains every
coefficient since $\ell\ge n$. Apply \eqref{eq:collision} with
$w(F)=\chi_j(F(\xi))\lambda_0(F^*)$.
\end{proof}

\subsection{Approximation error from the column}

Let $x=bA(\xi)B(\xi)$ have law $\mu$ and set
\[
 T_j^*=\frac N{\sqrt q}\E_\mu[\chi_j(x)\psi(x)] .
\]
Write $\widehat\mu(i)=\E_\mu\chi_i(x)$. By \eqref{eq:array} and
independence, $K_{i,1}=(N/\sqrt q)p^{\ell/2}\overline{\chi_i(b)}
\widehat\mu(i)$. Parseval and $|\psi|=1$ give
\begin{equation}\label{eq:all}
 \sum_j|T_j^*-G_j|^2
 =\frac Nq\sum_{x\ne0}|N\mu(x)-1|^2
 =\frac{N^2}q\sum_{i\ne0}|\widehat\mu(i)|^2
 =p^{-\ell}\sum_{i\ne0}|K_{i,1}|^2 .
\end{equation}
Keeping the factor $(N/q)^2$ in Lemma~\ref{lem:both} bounds this sum by
$p^{-\ell}(N/q)^2(N-H_A)V_0$. Since $N-H_A\le N-1$, we obtain
\begin{equation}\label{eq:mix}
 \E_{j\ne0}|T_j^*-G_j|^2\le p^{-\ell}V_0,\qquad
 \max_{j\ne0}|T_j^*-G_j|^2\le p^{n-\ell}V_0 .
\end{equation}

\paragraph{A finite example.}
Only $B$ needs the prime bound. In $A$ the smallest factor may
range over all $p^e$ monics of its degree $e$, since factoring out
the larger primes recovers it. This costs more character evaluations.

For $p=2$, $n=96$ and degrees $31,32,33$ this gives
$H_A=2^{31}I_{32}I_{33}$. For $B$ a prime of degree $\ell=32$ or $34$,
use $R_{32}=2^{16}$ and $R_{34}=2^{17}+2$ in \eqref{eq:prime} at $k=0$.
Inserting $|M_\ell|\le99/t$ gives $t|M_\ell|<96.01$. For every $f$
the complex RMS error of $T_j^*$ over $j\ne0$ is at most
\[
 96.01\sqrt{\frac{2^{96}}{2^\ell H_A}}<
 \begin{cases}0.048&\ell=32,\\0.024&\ell=34.\end{cases}
\]

\paragraph{A limitation for arbitrary weights.}
When $p=2$, fix any $j\ne0$ and write
$w_x=\overline{G_j}\chi_j(x)\psi(x)$ for $x\ne0$.
Then $\sum_x w_x=\sqrt q$ and $\sum_x w_x^2=0$, since
$\psi^2=1$ and $2j\ne0\bmod N$. Consider the probability law
\[
 \mu(x)=\frac{1+q^{-1/2}\operatorname{Im}w_x}{N}.
\]
It has $N\sum_x\mu(x)^2-1=1/(2q)$, yet substituting it into the definition of $T_j^*$
gives $T_j^*=G_j(1+\ii N/(2q))$, since
$\sum_x w_x\operatorname{Im}w_x=\ii N/2$.
The angular error tends to $\arctan(1/2)$. By the first equality
of \eqref{eq:all} the mean squared complex error is $O(1/q)$.
Thus the factor of order $q$ between mean and maximum squared error
can be necessary for arbitrary weights.

\section{Evaluation from a row}\label{sec:expansion}

We expand the trace phase in multiplicative characters so that the
average factors over primes. The coefficients have constant modulus
on $\mathcal L$ and vanish elsewhere (Lemma~\ref{lem:row}).

\subsection{The trace phase}

The residues of $AB/f$ at the roots of $f$ are the conjugates of
$x=bA(\xi)B(\xi)$. Summing gives Euler's trace formula~\cite[III, \S6]{serre}
\[
 \Tr(x)=[X^{-1}]\,AB/f=[z^k]\,A^*B^*/f^*,
\]
where the second equality uses $\deg(AB)=n+\ell$ and $k=\ell+1$.
This reads the coefficient of $X^{n-1}$ in $AB\bmod f$
as in~\cite[proof of Proposition~4.8]{kow}.
For $w\in U_k$ write $D(w)=e_p([z^k]w/f^*)$.

The group $U_k$ is the direct product of the cyclic groups generated
by $1+z^i$, $1\le i\le k$, $p\nmid i$. The order $e_i$ is the least
power of $p$ with $ie_i>k$. Indeed $(1+z^i)^{p^v}=1+z^{ip^v}$,
and the positions $ip^v\le k$ occur exactly once. At position $s=ip^v$,
multiplying by $(1+z^s)^a$ adds $a$ to that coefficient and leaves
earlier ones unchanged. In increasing order of $s$, divide by $(1+z^s)^a$
where $a$ is the current coefficient. This recovers the base-$p$
digits of the exponents in polynomial time.
A character is specified by the values
$\lambda(1+z^i)=\ee{\ell_i/e_i}$ with $\ell_i\bmod e_i$.

Write $k=i_0p^\nu$ with $p\nmid i_0$. Since
$(1+z^{i_0})^{p^\nu}=1+z^k$, membership in $\mathcal L$ means
$\ell_{i_0}=1+p m$ with $m\bmod p^\nu$. Setting all free digits
to zero gives $\lambda_0$. Choosing them independently and uniformly
samples $\mathcal L$.

\begin{lemma}\label{lem:row}
For $\lambda\in\mathcal L$ let $v_\lambda=1+\sum_{i=1}^{\ell/2}v_i z^i$
where $e_p(v_i)=\lambda(1+z^{k-i})$. For every admissible pair of
blocks and $j\ne0$ we have
\begin{equation}\label{eq:common}
 T_j^*=\E_{\lambda\in\mathcal L} Y_\lambda,\qquad
 Y_\lambda=\chi_j(b)\overline{\lambda(f^*v_\lambda)}K_{j,\lambda}.
\end{equation}
\end{lemma}
\begin{proof}
The argument parallels, in equal characteristic, the Lamprecht--Tate
formula for even conductor~\cite[Theorem~3.1]{lt}, here $k+1$.
In $U=\{u\in U_k:u\equiv1\bmod z^{\ell/2+1}\}$ multiplication adds
coefficients. The restriction of $\lambda$ to $U$ is therefore
$u\mapsto e_p([z^k]v_\lambda u)$. The kernel of restriction is the
dual of $U_k/U$, of order $p^{\ell/2}$. Thus the $p^\ell$ characters
in $\mathcal L$ give all $p^{\ell/2}$ possible $v_\lambda$ equally often.

For fixed $w$, condition on $v_\lambda=v$. Averaging
$\lambda(w/(f^*v))$ over these extensions gives zero unless
$u=w/(f^*v)\in U$. This selects exactly the truncation of $w/f^*$
through degree $\ell/2$. For this $v$ all extensions give
$\lambda(u)=e_p([z^k]vu)=D(w)$. Thus
\[
 D(w)=p^{\ell/2}\E_{\lambda\in\mathcal L}
       \big[\overline{\lambda(f^*v_\lambda)}\lambda(w)\big].
\]
The Fourier coefficients vanish off $\mathcal L$ and have
modulus $p^{-\ell/2}$ on it. Substitute $w=A^*B^*$ and use
independence. The scalar is
$(N/\sqrt q)p^{\ell/2}/\sqrt{H_A H_B}=(N/q)\sqrt C$.
\end{proof}

\subsection{Two ways to evaluate the average}

Write $a=\max D_A$ and $c=\max D_B$. Enumerating primes of degree
$e$ takes $p^e\poly(n)$ operations by modular powering and polynomial
gcds. At a single $\lambda$ we can accumulate the two blocks in
polynomial working space at costs $p^a\poly(n)$ and $p^c\poly(n)$,
counting each character call as one operation.

\paragraph{Full transform.}
For each factor build an array on $U_\ell$. For every polynomial $P$
in its support of size $H$ add $\chi_j(P(\xi))\lambda_0(P^*)/\sqrt H$
at $P^*\bmod z^{\ell+1}$. A radix-$p$ transform in the cyclic coordinates
gives the sums against every $\rho\in\widehat U_\ell$, hence the
factors of $Z_F(j,\lambda_0\rho)$. Multiply pointwise, reusing
identical arrays, and average \eqref{eq:common}.
The cost is $(p^a+p^c+p^\ell)\poly(n)$ operations.

\paragraph{Sampling.}
Suppose $\ell\ge n$. The row bound gives $\E|Y_\lambda|^2\le V_k$.
We use Russian roulette sampling~\cite[Section~3]{ak} with
inverse probability weighting~\cite{ht}. Lemma~\ref{lem:both} controls
both the probability of evaluating $B$ and the second moment.

\begin{lemma}\label{lem:coin}
For $\ell\ge n$ there is an unbiased estimator $W$ of $T_j^*$ with
$\E|W|^2\le2V_k$ that evaluates $Z_A$ on every draw and $Z_B$
with probability at most $2C/V_k$.
\end{lemma}
\begin{proof}
Draw $\lambda$ uniformly from $\mathcal L$ and abbreviate
$Z_F=Z_F(j,\lambda)$. Compute a dyadic $s$ satisfying
$1/4\le s-|Z_A|^2\le1$. Continue with probability
\[
 P=\frac{Cs}{V_k+Cs}.
\]
Return zero on stopping and $Y_\lambda/P$ on continuing.
Then $\E[W\mid\lambda]=Y_\lambda$ and
$\E P\le (C/V_k)\E s\le 2C/V_k$ by Lemma~\ref{lem:both}.
Since $|Y_\lambda|^2\le C|Z_A|^2|Z_B|^2$,
\[
 \E[|W|^2\mid\lambda]=|Y_\lambda|^2+
 \frac{V_k}{Cs}|Y_\lambda|^2\le |Y_\lambda|^2+V_k|Z_B|^2 .
\]
Average and use Lemma~\ref{lem:both} once more.
\end{proof}

For a tolerance $\delta>0$, $O(V_k/\delta^2)$ draws cost, in expectation,
\begin{equation}\label{eq:work}
 \delta^{-2}\big(p^a V_k+p^c C\big)\poly(n)
\end{equation}
operations. The two summands account for the two blocks.

\subsection{Bit complexity}\label{sec:bits}

For a nonzero field element, $\chi_j$ can be computed to $d$ bits in
expected $2^{O_p(\log^2 n)}\poly(n,d)$ bit operations by the theorem
of Kleinjung and Wesolowski~\cite[Theorem~1.1]{kw} for fixed characteristic.
Finding a root of $f$ in the field model of that theorem gives an
embedding in randomized polynomial time. The root and the resulting
logarithm to base $\gamma$ are checked by evaluation and exponentiation.
The exact exponent then determines the root of unity to any required
precision, independently of the random choices.

Put $\delta=2^{-r-5}$. To obtain $s$, approximate $|Z_A|^2$
within $1/4$ and add $1/2$. Use a fixed rounding rule. The resulting
$P$ is rational and can be sampled exactly by integer rejection.
Since $P^{-1}\le1+4V_k/C$, computing $Y_\lambda$ within
$\delta/(4(1+4V_k/C))$ and rounding the quotient within $\delta/4$
gives error at most $\delta/2$ on every draw.

For either evaluation, approximate the roots of unity and scale factors
to $B_0=r+O_p(n)$ fractional bits and do the sums and products exactly
as dyadics. To bound the error, expand the computation formally.
Each radix-$p$ transform has $\ell$ stages, with one combined root
of unity per path per stage. Each term uses one common frequency
and one polynomial per factor. Thus there are at most $p^{\ell+\deg(AB)}$ terms,
each with $O_p(n^2)$ inputs. The scale factors $1/\sqrt H$ and the
overall normalization contribute at most $p^{O(n)}$ to any partial
product, even after rounding. Telescoping the product differences
therefore bounds the total error by $2^{-B_0}p^{O(n)}$. This suffices
for the stated tolerances, including error $\delta/2$ in the full
average, with a large enough constant in $B_0$.
This precision also suffices for $s$ since $|Z_A|\le\sqrt{H_A}$
and $V_k/C\le (n+k+3)^{2h}=p^{O(n)}$ by distinctness ($h^2\le2\ell$).
The exact dyadics use $O_p(n^2 B_0)$ bits. A sum of $S$ rounded draws
needs $O(\log S)$ extra bits. Round each final average within $\delta/2$.
Roots of unity and scale factors can be computed by range reduction,
Taylor series and square root extraction.
Character evaluation adds an expected factor
$2^{O_p(\log^2 n)}\poly(n,r)$ for bit operations. The full evaluation
has a fixed order of arithmetic, so its output is independent of the
randomness in character evaluation.

\section{Choosing the degrees}\label{sec:ordinary}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given a total degree $m$ and a number of factors $t$, use $t$
distinct degrees as close as possible to $m/t$. Start with
consecutive integers whose sum falls short of $m$ by $0\le u<t$,
then increase the largest $u$ by one. All degrees are $m/t+O(t)$.

For either block $F$ of primes, distinctness alone gives
\begin{equation}\label{eq:cost}
 \log_p C_F=\tfrac12 |D_F|\log_p n+O_p(\sqrt n).
\end{equation}
Indeed, $e\le p^e/I_e\le2e$ and $|D_F|\le2\sqrt n$. The total
deviation of the logarithms from $\log\sqrt n$ is bounded by
\[
 \sum_{e\in D_F}\left|\log\frac{e}{\sqrt n}\right|
 \le\int_0^{\sqrt n}\log\frac{\sqrt n}{x}\,dx+
 \frac{\deg F}{\sqrt n}\le3\sqrt n .
\]
For $A$ take $t=\lceil n/d\rceil$ with $R/\sqrt2\le d=o(n)$.
Then $a\le d+O(t)=d+o(R)$ and $\log_p C_A=R^2/(2d)+o(R)$.

For $B$ choose the least positive even $\ell$ with
$p^\ell\ge wV_0/\delta^2$, where $V_0=C_A(n+3)^{2h}$ and $w=q$ for
sampling or $w=1$ for the full transform. By \eqref{eq:mix} this
bounds the approximation error by $\delta$ in the required norm.
Split $\ell$ among $h$ degrees by the same rule as for $A$.

Round $\log_p n$ and $r\log_p 2$ up by integer powering, then
round $d$ up by integer square root. This changes $d$ by $o(R)$.
Check $\ell+1\le2n$ before splitting $\ell$ and each prime degree
against $[1,n-1]$ before computing counts as in Section~\ref{sec:tools}.
If a check fails, sum directly to error $\delta$ using $r+O_p(n)$ bits.
The choices below eventually avoid this fallback.

\paragraph{Sampled transform.}
Take $d$ of order $R$ and $h=\lceil n/(2d)\rceil$. Then
$n<\ell=n+O_p(r+R)$, so $c=2d+o(R)$ since $(\ell-n)/h=o(R)$.
By \eqref{eq:cost}, $\log_p C_B=R^2/(4d)+o(R)$. Since $n+k+3\sim2n$,
\[
 \log_p V_k=\frac{3R^2}{2d}+o(R),\qquad
 \log_p C=\frac{3R^2}{4d}+o(R).
\]
The exponents in \eqref{eq:work} balance at $d=(\sqrt3/2)R$, where
\[
 d+\frac{3R^2}{2d}=2d+\frac{3R^2}{4d}=3d .
\]
Stream $S=\lceil2V_k/\delta^2\rceil$ independent draws of $W$.
By Lemma~\ref{lem:coin} their exact average has mean squared
error at most $2V_k/S\le\delta^2$ about $T_j^*$. Thus $\log S=O_p(n)$
and the expected bit cost is $2^{2r}p^{(3\sqrt3/2+o(1))R}$.

\paragraph{Full transform.}
Take $h=1$. Then $c=\ell=2r\log_p 2+R^2/(2d)+o(R)$.
Balancing $p^a$ and $p^\ell$ gives
$d=2r\log_p 2+R^2/(2d)$, whose positive solution is $D_r$.
Thus $\ell=o(n)$ and the expected bit cost is $p^{D_r+o(R)}$.
Evaluating \eqref{eq:common} in full requires no row bound.
For $r=o(R)$ we recover the classical smoothness parameter
$d\sim R/\sqrt2$~\cite[Section~4]{odlyzko}. Here enumeration and
the transform contribute additively to the cost.

\paragraph{A common error bound.}
Write $\|\cdot\|_2$ for the RMS over the choices in each part of the
theorem. The approximation, sampling and arithmetic errors each have
norm at most $\delta$. Hence $\|T_j-G_j\|_2\le3\delta$.

Put $u_j=T_j/|T_j|$ when $T_j\ne0$ and $u_j=1$ otherwise.
The reverse triangle inequality gives $|u_j-G_j|\le2|T_j-G_j|$.
A minor arc of the unit circle has length at most $\pi/2$ times
its chord. For $y=\gamma^v$, evaluate $\arg u_j-2\pi jv/N$ modulo
$2\pi$ with error at most $\delta$. Uniformly in $y$ this gives
\begin{equation}\label{eq:angle}
 \Delta_j\le\pi|T_j-G_j|+\delta.
\end{equation}
Thus $\|\Delta_j\|_2\le(3\pi+1)\delta<2^{-r-1}$ in both cases.
The logarithm of $y$ uses Section~\ref{sec:bits}. The argument of
a nonzero dyadic of polynomial bit length can be computed in polynomial
time by range reduction and the arctangent series.
\end{proof}

For a prescribed $j$, the sampling error exceeds $2\delta$ with
probability at most $1/4$. Thus $|T_j-G_j|\le4\delta$ with probability
at least $3/4$. When a majority of independent estimates satisfy this
bound, their coordinatewise median has error at most $4\sqrt2\,\delta$,
so $\Delta_j\le(4\sqrt2\,\pi+1)\delta<2^{-r}$. The binomial tail gives
failure at most $\beta\in(0,1)$ after $O(\log(2/\beta))$ repetitions.

\paragraph{Flexibility at finite degrees.}
One can also take $A=XA_0$ with $A_0$ a block of degree $n-1$.
Then $H_A=H_{A_0}$, $C_A=pC_{A_0}$ and
$Z_A(i,\lambda)=\chi_i(\xi)Z_{A_0}(i,\lambda)$ since $X^*=1$.
The column proof still applies, and the row and sampling bounds
now hold for $\ell\ge n-1$ since the constant coefficient is fixed.
For either choice of $A$, one can tune the continuation probability
to $P=s/(J+s)$ for any integer $J\ge1$. The proof of
Lemma~\ref{lem:coin} gives $\E P\le2/J$ and
$\E|W|^2\le V_k+JC$, with $P^{-1}\le1+4J$.
The same precision suffices when $\log J=O_p(n)$.

\begin{corollary}[Sampling a phase observation]\label{cor:phase}
For integers $1\le s=o(n)$, $y\ne0$ and $\nu\in\{1,2\}$,
in expected time $p^{D_s+o(R)}$ one can sample $(J,U)$ within total
variation distance $2^{-s}$ of the law
\begin{equation}\label{eq:phase}
 \Pr(J=j,U=u)=\frac{1+\Rea(\bar u e^{\ii\nu\theta_{j,y}})}{4(N-1)}
 \qquad(1\le j<N,\ u\in\U=\{1,-1,\ii,-\ii\}).
\end{equation}
The target law has $\E[U\mid J=j]=e^{\ii\nu\theta_{j,y}}/2$.
\end{corollary}
\begin{proof}
Draw $J$ uniformly by rejection and use the full transform with $r=s$.
Substituting $\widehat\theta$ for
$\theta$ changes the conditional law by at most
$\nu d(\widehat\theta,\theta)/2$ in total variation, hence by at most
$2^{-s-1}$ on average by Cauchy--Schwarz. Choose the real or imaginary
axis uniformly, then a sign with mean the corresponding component
of $e^{\ii\nu\widehat\theta}$. Approximate the probability of a positive
sign within $2^{-s-2}$ and round to the nearest multiple of $2^{-s-1}$
in $[0,1]$. The total error is at most $2^{-s-1}+2^{-s-1}=2^{-s}$.
\end{proof}

\section*{Use of AI}
Astra~6.3 (OpenAI) wrote this manuscript based on a human-guided study
of quantum algorithms for demonstrating quantum advantage in which
Claude Opus~5.5 (Anthropic) identified efficient algorithms for
estimating Gauss sums. Astra~6.3 refined the proofs, which
Gemini~4 Neon (Google) and Claude Fable~5.1 (Anthropic) subsequently
checked during drafting.

\clearpage
\appendix
\section{High precision without sampling error}\label{sec:point}

\begin{theorem}[Arbitrary precision without sampling error]\label{thm:point}
For every $j,y\ne0$ and integer $r\ge1$, a classical algorithm
returns approximations to $G_j$ and $\theta_{j,y}$ with absolute and
angular errors at most $2^{-r}$, respectively. Given access to
$\chi_j$ to $r+O_p(n)$ bits, the algorithm is deterministic and uses
$\sqrt q\,\poly(n,r)$ time and polynomial working space, excluding
the cost of character evaluation. Including character evaluation
from $f,\gamma,j,y$, it has zero failure probability and expected bit cost
\[
 \sqrt q\,2^{O_p(\log^2 n)}\poly(n,r).
\]
\end{theorem}

Nguyen and Schmidt's exact algebraic method~\cite{ns} includes a
shortest vector search in a lattice whose rank depends on the character order.
For Dirichlet characters, Cohen and Zagier~\cite[Section~1]{cz} and
Hiary~\cite[Section~6]{hiary} use Poisson summation to express a Gauss
sum as a ratio of series of effective length about the square root
of the conductor (see also~\cite{lucia}). The denominator can vanish
at the symmetry point. In our finite-field
version, Lemma~\ref{lem:select} selects a frequency with a guaranteed
lower bound on the denominator.

Fix $j\ne0$ and extend $\chi=\chi_j$ by $\chi(0)=0$.
Set $m=\lfloor n/2\rfloor$, $\mathcal V=\F_p^m$ and
$M=p^m$. Fix any injective $\F_p$-linear map $\iota\colon \mathcal V\to\F_q$ and any
$a\notin \iota(\mathcal V)$. For instance use the first $m$ vectors of the power
basis for the columns of $\iota$ and the next vector for $a$.
Define $\iota^*$ by $t\cdot \iota^*z=\Tr(z\iota t)$. For $b\in \mathcal V$ put
\[
 S_b=\sum_{t\in \mathcal V}\chi(a+\iota t)e_p(b\cdot t),\qquad
 Q_b=\frac M{\sqrt q}\sum_{\iota^*z=b}\overline{\chi(z)}\psi(-az).
\]
Since $\sum_x\chi(x)\psi(zx)=\sqrt q\,G_j\overline{\chi(z)}$,
Fourier inversion and orthogonality in $t$ give
\begin{equation}\label{eq:ratio}
 S_b=G_jQ_b .
\end{equation}
The trace pairing is nondegenerate, so $\iota^*$ is surjective and every
fibre has size $q/M$.

To avoid storing a full transform, we follow one frequency prefix
at a time using Fourier energies as in the Goldreich--Levin and
Kushilevitz--Mansour algorithms~\cite{gl,km}.

\begin{lemma}\label{lem:select}
One can deterministically select $b$ with $|S_b|^2\ge M-1/4$
using $O_p(mM)$ character evaluations to $O_p(n)$ bits and polynomial
working space apart from character evaluation.
\end{lemma}
\begin{proof}
For a prefix $c\in\F_p^i$ of the frequency define
\[
 E_i(c)=\sum_{v\in\F_p^{m-i}}
 \left|\sum_{u\in\F_p^i}\chi(a+\iota(u,v))e_p(c\cdot u)\right|^2 .
\]
Then $E_0=M$ since $a\notin \iota(\mathcal V)$, and $E_m(b)=|S_b|^2$.
Orthogonality in the next digit gives
\[
 \frac1p\sum_{d\in\F_p} E_{i+1}(c,d)=E_i(c).
\]
Compute the $p$ child energies to absolute error at most $1/(8m)$
and retain a largest computed value, breaking ties in a fixed order.
The true energy drops by at most $1/(4m)$ per step.

Each energy takes one pass over $M$ values, accumulating one inner
sum at a time. Round each complex summand to a dyadic within
$1/(32mM^2)$ and perform the remaining sums and squared moduli exactly.
For inner sums of length $L$, the error per squared modulus is at most
$3L^2/(32mM^2)$. There are $M/L$ such sums, giving the required
precision with $O_p(n)$ bits per accumulator.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:point}]
For the selected $b$, \eqref{eq:ratio} gives $|Q_b|=|S_b|\ge1$.
Compute $S_b,Q_b$ to absolute error $\eta=2^{-r-8}$. Then
\[
 \left|\frac{\widetilde S_b}{\widetilde Q_b}-G_j\right|
 \le\frac{2\eta}{|\widetilde Q_b|}\le4\eta .
\]
Round the ratio to a dyadic $\widehat G_j$ within error $\eta$, so
$|\widehat G_j-G_j|\le 5\eta$. Multiplying $\widehat G_j$ by
$\overline{\widetilde\chi_j(y)}$, where $\chi_j(y)$ is evaluated to
error $\eta$, approximates $e^{\ii\theta_{j,y}}=\overline{\chi_j(y)}G_j$
within $7\eta$. Computing its argument to error $\eta$ gives angular
error at most $(7\pi+1)\eta$ by the chord bound in \eqref{eq:angle}.
Both errors are below $2^{-r}$.

Solve $\iota^*z=b$ by linear algebra and enumerate its solutions,
skipping $z=0$ since $\chi(0)=0$.
The two sums require $r+O_p(n)$ bits of working precision, including
the scale factor. With character values supplied to this precision,
Lemma~\ref{lem:select} and the final two sums take deterministic time
$(mM+q/M)\poly(n,r)$ and polynomial working space. Since
$M+q/M=O_p(\sqrt q)$, the character evaluation bound in
Section~\ref{sec:bits} gives the stated expected bit cost.
\end{proof}

\paragraph{A limitation of direct enumeration.}
For any $w\colon\F_q\to\mathbb C$ not identically zero, let $\widehat w$ be its unitary
additive Fourier transform and let $U,W$ denote their respective
support sizes. The bounds
$\|\widehat w\|_\infty\le\sqrt{U/q}\,\|w\|_2$ and
$\|w\|_2^2=\|\widehat w\|_2^2\le W\|\widehat w\|_\infty^2$
give the classical uncertainty bound $UW\ge q$~\cite{ds,smith}.
Thus enumerating both supports in a Fourier ratio
requires at least $2\sqrt q$ indices. The modulated affine subspace
in \eqref{eq:ratio} attains $UW=q$. This argument concerns only
algorithms that explicitly enumerate both supports.

\end{document}